\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,booktabs,graphicx}
\usepackage[letterpaper,textwidth=6.04in,textheight=8.78in,
            hcentering,top=1.07in,headheight=14pt,headsep=17pt,footskip=24pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{16,55,90}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksopen=false,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Long gaps in exponentials of polynomials with constrained complex coefficients},
 pdfsubject={Complex analysis and power series},
 pdfauthor={Yu Peng},
 pdfkeywords={exponential of a polynomial, coefficient gaps, power sums, conjugate interpolation, contraction mapping}}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\numberwithin{equation}{section}

\allowdisplaybreaks[1]

\title[Long coefficient gaps in exponentials]{Long gaps in exponentials of polynomials with constrained complex coefficients}
\author{Yu Peng}
\hypersetup{bookmarksdepth=2}
\date{}

\begin{document}
\begin{abstract}
Fix \(0<\eta<1\). For every sufficiently large \(n\) we construct
a polynomial \(P(z)=\sum_{j=1}^n a_jz^j\) such that the first
\(\lfloor\eta n\rfloor\) Taylor coefficients of \(e^P\) after degree
\(n\) vanish exactly. We impose \(\Re a_1\ge c>0\),
\(\lvert a_j\rvert\le n(B/n)^j\) and
\(\lvert a_j\rvert^2\le B^j\Re a_j\), with \(c,B\) independent of \(n\).
The construction prescribes the real parts of a block of coefficients
by interpolation at conjugate points and corrects a disjoint block
by a contraction. A degree argument rules out a gap of length \(n\).
\end{abstract}
\maketitle
\markboth{Y. Peng}{Long coefficient gaps in exponentials}

\begingroup
\hypersetup{linkcolor=black}
\linespread{1.22}\selectfont
\tableofcontents
\endgroup
\clearpage

\newcommand{\BRe}{\mathcal R}
\newcommand{\BPi}{\Pi_I}
\newcommand{\BT}{\mathcal T}
\newcommand{\BL}{\mathcal L}
\newcommand{\BN}{\mathcal N}

\section{The gap problem}

Write \([z^j]F\) for coefficient extraction. For \(B>1\), the constraint
\(\lvert a_j\rvert^2\le B^j\Re a_j\) places \(a_j\) in the closed disk
with diameter \([0,B^j]\). Thus every nonzero coefficient has positive
real part. If all coefficients are real and \(a_1>0\), then
\([z^t]\exp(P)\ge a_1^t/t!>0\) for every \(t\). Complex coefficients
admit a different behavior.

\begin{theorem}\label{thm:gap}
For each fixed \(0<\eta<1\) there exist \(c>0\), \(B>1\) and \(n_0\)
such that for every integer \(n\ge n_0\) there is a polynomial
\(P(z)=\sum_{j=1}^{n}a_jz^j\) with complex coefficients satisfying
\begin{equation}\label{eq:disks}
 \Re a_1\ge c,\qquad
 |a_j|\le n(B/n)^j,\qquad
 |a_j|^2\le B^j\Re a_j\quad(1\le j\le n)
\end{equation}
and
\begin{equation}\label{eq:gap}
 [z^t]\exp(P)=0\qquad(n+1\le t\le n+\lfloor\eta n\rfloor).
\end{equation}
For \(\eta=1\), \eqref{eq:gap} is impossible for any nonconstant
\(P\) of degree at most \(n\) with \(P(0)=0\).
\end{theorem}

\begin{proof}[Proof of the endpoint obstruction]
Let \(F=e^P\) and let \(Q\) be its Taylor polynomial of degree at most
\(n\). A gap of length \(n\) gives \(F-Q=O(z^{2n+1})\). Since
\(F'=P'F\), it follows that \(Q'-P'Q=O(z^{2n})\). The polynomial on
the left has degree at most \(2n-1\) and hence is zero. But \(Q(0)=1\),
and a nonzero \(P'\) makes \(P'Q\) have degree at least \(\deg Q\),
whereas \(Q'\) has smaller degree or is zero.
\end{proof}

\begin{example}\label{ex:quadratic}
Take \(n=2\), \(a=1+2i\) and \(P=az-a^2z^2/6\). Here
\(a_2=1/2-2i/3\), and \eqref{eq:disks} holds with \(c=1\), \(B=5\).
The cubic coefficient is \(a^3/6-a^3/6=0\), while the quartic
coefficient is \(-a^4/36\). This checks the endpoint distinction at
the first degree where cancellation can occur.
\end{example}

We develop the construction of the research note \cite{PM725B005}.
We keep track of the order in which its exponential bounds are chosen.
All implicit constants below may depend on the fixed \(\eta\).
Within power series identities \(O(z^a)\) means divisibility by \(z^a\).

\section{A polynomial with a gap in its logarithm}

Set
\[
 m=\lfloor\eta n\rfloor,\qquad
 k=\left\lfloor\frac{(1-\eta)n}{8}\right\rfloor,\qquad
 s=2k,\qquad d=n-s.
\]
We take \(n\) large enough that \(k\ge2\) and \(m\ge1\). The two
separations used below follow from a single bound,
\begin{equation}\label{eq:separation}
 d-(s+m)=2d-(n+m)=n-m-4k\ge (1-\eta)n/2>0.
\end{equation}
In particular \(d\ge 3n/4\). The first separation lets us edit the
coefficients from \(s+1\) to \(s+m\) below degree \(d\). The second
makes a logarithm linear in its high-degree perturbation to the
required order.

\begin{lemma}\label{lem:rescale}
Suppose \(Q(0)=1\), \(\deg Q\le n\), and put \(b_j=[z^j]\log Q\).
It suffices to have constants \(c,E>0\), independent of \(n\), with
\begin{equation}\label{eq:targets}
\begin{aligned}
 \Re b_1&\ge cn,\\
 \Re b_j&\ge 1/(2j),& |b_j|&\le 2n/j &&(1\le j<d),\\
 \Re b_j&\ge 1,& |b_j|&\le e^{En} &&(d\le j\le n),\\
 b_{n+i}&=0 && &&(1\le i\le m).
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Put \(a_j=b_j/n^j\) for \(1\le j\le n\). Then
\(P(z)=\log Q(z/n)+O(z^{n+m+1})\), so \(e^{P(z)}\) agrees with
\(Q(z/n)\) through degree \(n+m\). For the disk bound we have
\[
 \frac{|a_j|^2}{\Re a_j}\le
 \begin{cases}
  4/c & j=1,\\
  8n^{2-j}/j & 2\le j<d,\\
  e^{2En}n^{-j} & d\le j\le n.
 \end{cases}
\]
The last expression is at most \(1\) for large \(n\) by \(d\ge3n/4\).
Taking \(B\ge\max(4,4/c,e^{4E/3})\) also yields
\(|b_j|\le nB^j\) for every \(1\le j\le n\).
\end{proof}

\section{Low coefficients and conjugate interpolation}

For a polynomial \(W\), write \(\bar W\) for conjugation of its
coefficients, and \(\BRe W=(W+\bar W)/2\). At a complex argument
\(\alpha\), the identity is \(\bar W(\alpha)=\overline{W(\bar\alpha)}\).
This convention matters at the interpolation nodes.

\subsection{A set of points with controlled power sums}

Let \(q=2k-2\) and define
\[
 \beta_0=e^{i/(10n)},\qquad
 \beta_\ell=\frac{1+\exp(i(2\ell-1)\pi/q)}{8}
 \quad(1\le\ell\le k-1),\qquad
 D(z)=\prod_{\ell=0}^{k-1}(1-\beta_\ell z).
\]
All nodes are distinct and in the open upper half-plane, and
\(|\beta_\ell|\le1/4\) for \(\ell\ge1\). Write
\(D^*(x)=x^kD(1/x)\).

\begin{lemma}\label{lem:nodes}
For \(1\le j\le n\), \(u_j=[z^j](-\log D)\) satisfies
\[
 \Re u_j\ge \frac{9}{10j},\qquad |u_j|\le k/j,\qquad
 \Re u_1\ge (k-1)/8.
\]
At each \(\alpha=\bar\beta_\ell\) we have
\begin{equation}\label{eq:derivative}
 |D^*(\alpha)|\,|(\overline{D^*})'(\alpha)|\ge e^{-Cn}
\end{equation}
for some \(C>0\).
\end{lemma}

\begin{proof}
Expanding the logarithms gives \(ju_j=\sum_{\ell=0}^{k-1}\beta_\ell^j\).
The small nodes and their conjugates form the set
\(\{(1+w)/8:w^q=-1\}\). For \(1\le j<q\), summing the binomial
expansion kills each nonconstant power of \(w\), giving
\[
 \sum_{\ell=1}^{k-1}\Re(\beta_\ell^j)=(k-1)8^{-j}.
\]
For \(q\le j\le n\) the same sum has modulus at most \(k4^{-q}=o(1)\).
Now \(\Re(\beta_0^j)\ge\cos(1/10)\), which proves the first bounds.

For \eqref{eq:derivative}, differentiate
\[
 D^*(x)\overline{D^*}(x)
  =(x-\beta_0)(x-\bar\beta_0)\big((x-1/8)^q+8^{-q}\big)
\]
at \(\alpha\). At a small node the derivative of the last factor
has modulus \(q\,8^{1-q}\) and both remaining distances are at least
\(3/4\). At \(\bar\beta_0\) the derivative has modulus at least
\(2\sin(1/(10n))(3/4)^q\). Both bounds are of the required size.
\end{proof}

\subsection{Assigning the real parts of the high block}

Write \(\|W\|_1\) for the sum of absolute values of coefficients and
\(A_s(z)=\sum_{j=0}^s z^j\).

\begin{lemma}\label{lem:interpolate}
There is a polynomial \(V\) of degree at most \(k\) such that
\(\BRe(VD)=A_s\) and \(\|V\|_1\le e^{C'n}\) for some \(C'>0\).
\end{lemma}

\begin{proof}
Use the \(k\) roots \(\alpha\) of \(\overline{D^*}\) and set
\[
 V_0(x)=\sum_{\alpha}
 \frac{2A_s(\alpha)}{D^*(\alpha)(\overline{D^*})'(\alpha)}
 \frac{\overline{D^*}(x)}{x-\alpha}.
\]
This has degree less than \(k\). The last polynomial factor in each
summand has coefficient norm at most \(2^{k-1}\). Inequality
\eqref{eq:derivative} and \(|A_s(\alpha)|\le s+1\) give
\(\|V_0\|_1\le 2k(s+1)2^{k-1}e^{Cn}\).

At each interpolation node, \((V_0D^*)(\alpha)=2A_s(\alpha)\) and
\((\bar V_0\overline{D^*})(\alpha)=0\). Hence the real polynomial
\(A_s-\BRe(V_0D^*)\) vanishes at all the nodes and their conjugates.
It is monic of degree \(2k\) because \(\deg(V_0D^*)<2k\). Thus it
equals \(D^*\overline{D^*}\). Put \(V^*=V_0+\overline{D^*}\). Then
\(\BRe(V^*D^*)=A_s\). Reversing both factors at degree \(k\) and using
\(z^{2k}A_s(1/z)=A_s(z)\) proves the assertion for \(V(z)=z^kV^*(1/z)\).
\end{proof}

Choose \(C_0>C'+2\), \(\epsilon=e^{-C_0n}\), and
\[
 H=i\bar D+\epsilon V,\qquad r=1/16.
\]
The product \(\bar D D\) has real coefficients, so
\begin{equation}\label{eq:real}
 \BRe(HD)=\epsilon A_s,\qquad \deg(HD)\le s.
\end{equation}
On \(|z|\le r\) both \(|D|\) and \(|\bar D|\) lie between
\((1-r)^k\) and \((1+r)^k\). Since
\(\epsilon\|V\|_1\le e^{-2n}\), the functions \(D,H,1/D,1/H\) are all
holomorphic and bounded by \(e^{O(n)}\) on this disk.

\section{Exact correction by a triangular inverse}

Let \(U_0=[1/D]_{<d}\) denote truncation below degree \(d\). Put
\(I=\{s+1,\ldots,s+m\}\) and let \(\BPi\) project onto these powers.
Work in the space of polynomials \(h=\BPi h\) with norm \(\|\cdot\|_1\).
For \(U_h=U_0+h\), consider
\[
 Q=U_h+\Lambda z^d H.
\]
Here \(\Lambda>0\) will be chosen last. Equation \eqref{eq:separation}
implies \(Q(0)=1\) and \(\deg Q\le d+k=n-k\). Since \(2d>n+m\),
formal series give
\begin{equation}\label{eq:expansion}
 \log Q=\log U_h+\Lambda z^d H/U_h+O(z^{n+m+1}).
\end{equation}
No zero-free disk for \(Q\) is needed. Because \(d+I=\{n+1,\ldots,n+m\}\),
the logarithmic gap is equivalent to
\begin{equation}\label{eq:finite}
 \BPi(H/U_h)+\Lambda^{-1}\BT(h)=0,\qquad
 \BT(h)=\sum_{i\in I}\big([z^{d+i}]\log U_h\big)z^i.
\end{equation}

\begin{lemma}\label{lem:inverse}
The map \(h\mapsto\BPi(H/U_h)\) vanishes at zero. Its linear part
\(\BL\) there and its inverse on the indicated space are
\[
 \BL h=-\BPi(HD^2h),\qquad
 \BL^{-1}y=-\BPi\big(y/(HD^2)\big).
\]
\end{lemma}

\begin{proof}
Since \(U_0^{-1}=D+O(z^d)\) and \(\max I<d\), the constant term of
the map is \(\BPi(HD)=0\) by the degree bound in \eqref{eq:real}.
Its linear part is \(-\BPi(Hh/U_0^2)\), giving the displayed formula.
Multiplying a series supported in degrees at least \(s+1\) by a
power series cannot introduce lower degrees. Terms dropped above
\(s+m\) can never return to \(I\) under a second multiplication.
The two projected products thus compose to the identity in either
order, as \(H(0)D(0)^2\ne0\).
\end{proof}

\begin{lemma}\label{lem:bounds}
Write \(\BN(h)=\BPi(H/U_h)-\BL h\). For some fixed \(C\ge\max(1,C_0)\)
and \(M=e^{Cn}\), the following estimates hold whenever
\(\|h\|_1,\|g\|_1\le e^{-n}\),
\begin{align*}
 \|\BL^{-1}\|_{1\to1}&\le M,\\
 \|\BN(h)-\BN(g)\|_1
 &\le M(\|h\|_1+\|g\|_1)\|h-g\|_1,\\
 \|\BT(h)\|_1&\le M,\qquad
 \|\BT(h)-\BT(g)\|_1\le M\|h-g\|_1.
\end{align*}
For every \(0\le j\le 2n\) we may also take
\[
 |[z^j]\log U_h|,\ |[z^j]HD|\le M,\qquad
 |[z^j](\log U_h-\log U_g)|\le M\|h-g\|_1.
\]
\end{lemma}

\begin{proof}
On \(|z|=1/2\) the function \(1/D\) is bounded by \(2^k\). Cauchy's
estimate and the geometric series give, on \(|z|\le r\),
\[
 |U_hD-1|
 \le(1+r)^k\left(2^k\frac{(2r)^d}{1-2r}+\|h\|_1\right)=o(1),
\]
since \(k\le n/8\), \(d\ge3n/4\) and \(r=1/16\). Thus \(U_h\)
has no zeros there and both \(U_h\) and \(1/U_h\) are bounded by
\(e^{O(n)}\). Use the branch
\(\log U_h=-\log D+\log(U_hD)\) with constant term zero. Each factor of
\(D\) has a convergent logarithmic series on the disk and \(U_hD\)
is uniformly close to \(1\). For the difference of logarithms,
integrate \((h-g)/U_{g+t(h-g)}\) over \(0\le t\le1\).

In the nonlinear difference we can replace \(D^2\) by \(U_0^{-2}\)
below degree \(d\). This gives
\[
 \BN(h)-\BN(g)=\BPi\left[
 H(h-g)\left(\frac{1}{U_0^2}-\frac{1}{U_hU_g}\right)\right].
\]
The numerator in the parentheses after clearing denominators is
\(U_0(h+g)+hg\). The disk bound for the function inside the projection
is at most \(e^{O(n)}(\|h\|_1+\|g\|_1)\|h-g\|_1\).
Finally, any analytic function bounded by \(L\) on the disk contributes
at most \((2n+1)r^{-2n}L\) in coefficient norm through degree \(2n\).
Apply this to the preceding functions and to \(1/(HD^2)\) in
Lemma~\ref{lem:inverse}. All exponential factors are absorbed
in a single \(M\) chosen before \(\Lambda\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gap}]
Choose \(\Lambda=M^8\) and \(\rho=M^{-4}\). On \(\|h\|_1\le\rho\)
define
\[
 \Phi(h)=-\BL^{-1}\big(\BN(h)+\Lambda^{-1}\BT(h)\big).
\]
Since \(\BN(0)=0\), Lemma~\ref{lem:bounds} gives
\begin{align*}
 \|\Phi(h)\|_1&\le M^2(\rho^2+\Lambda^{-1})=2M^{-6}\le\rho,\\
 \operatorname{Lip}(\Phi)&\le2M^{-2}+M^{-6}<1/2
\end{align*}
for large \(n\). The closed ball is complete, so its fixed point solves
\eqref{eq:finite} exactly. In particular the last line of
\eqref{eq:targets} holds.

For \(j<d\), \eqref{eq:expansion} gives \(b_j=[z^j]\log U_h\).
The identity \(\log U_0=-\log D+O(z^d)\) yields
\[
 |b_j-u_j|\le M\rho=M^{-3}.
\]
Lemma~\ref{lem:nodes} gives the desired low-degree bounds. Moreover,
\(b_1=u_1\) since \(\min I>1\), and \((k-1)/8\ge(1-\eta)n/128\)
for large \(n\).

For \(d\le j\le n\), the index \(j-d\) lies in \([0,s]\).
The polynomial \(h\) starts after this interval, so
\([z^{j-d}](H/U_h)=[z^{j-d}]HD\). Equations \eqref{eq:real}
and \eqref{eq:expansion} imply
\[
 \Re b_j\ge\Lambda\epsilon-M\ge M^7-M\ge1,\qquad
 |b_j|\le M+M^9\le M^{10},
\]
using \(C\ge C_0\). Thus \eqref{eq:targets} holds with
\(c=(1-\eta)/128\) and \(E=10C\). Lemma~\ref{lem:rescale} finishes
the construction.
\end{proof}

\section{Equivalent tests and limits of the result}

There are two useful ways to compare the problem with earlier work.
First, a polynomial \(Q\) with \(Q(0)=1\) admits the factorization
\(Q(z)=\prod_{\nu=1}^{\deg Q}(1-\gamma_\nu z)\). Hence
\[
 -j[z^j]\log Q=\sum_{\nu=1}^{\deg Q}\gamma_\nu^j.
\]
The missing coefficients of \(\log Q\) are consecutive vanishing
power sums. A comparison with results about power sums must also
track the signs and sizes of the earlier sums.

Second, write \(W(z)=Q(z/n)\) in the construction. For \(P(0)=0\)
and \(W(0)=1\) one has
\[
 e^P-W=O(z^{n+m+1})
 \quad\Longleftrightarrow\quad
 W'-P'W=O(z^{n+m}),
\]
by differentiating \(e^{-P}W\) and using its constant term. This
is a high-order contact condition in which both polynomials vary
with \(n\). The construction even gives \(\deg W\le n-k\), so the
vanishing begins by degree \(n-k+1\). The bound on \(\Re b_n\)
ensures that \(P\) itself has degree \(n\).

\begin{question}
Can one impose \eqref{eq:disks} with fixed \(B,c\) and require
vanishing at every degree from \(n+1\) through \(2n-1\) for all
sufficiently large \(n\)?
\end{question}

The proof uses \(k\) proportional to \(n\), with the proportionality
depending on \(\eta\). For a target length \(n-1\) the prescribed
\(k\) is zero. Even for a sequence \(\eta\to1\), the lower bound
on \(\Re a_1\) produced here degenerates. The fixed-fraction theorem
does not resolve this question.

In particular, the simultaneous imposition of the three
constraints~\eqref{eq:disks}---the positive real-part lower bound on
\(a_1\), the geometric amplitude decay, and the complex disk
conditions---is essential: relaxing the disk conditions allows
substantially simpler constructions with negative real parts in higher
coefficients.

\section*{Formal verification}
\begingroup\sloppy
The main gap construction, the uniform coefficient bounds, and the
companion contact-order obstruction of this article have been
formalized in Lean~4.36.0 (commit
\texttt{611c117bfaf7}, Mathlib
\texttt{fc4f59e577fe}) across 13~project
modules (\texttt{3{,}731} lines) in the companion
\nolinkurl{ProofMesh725-Lean4-Nine} archive, compiled with
\nolinkurl{-DwarningAsError=true} with zero errors, zero warnings, and no
\texttt{sorry}. The top-level entries \nolinkurl{Nine.B005Full.gap} and
\nolinkurl{Nine.B005Full.full_bounds} (\nolinkurl{Nine/B005Full.lean}),
together with \nolinkurl{Nine.B005Extra.extended_gap} and
\nolinkurl{Nine.B005Contact.polynomial_contact}, have been independently
replayed with \nolinkurl{LeanChecker.replayFromImports} and depend only on
the standard axioms \texttt{propext}, \nolinkurl{Classical.choice}, and
\nolinkurl{Quot.sound}. The entire \texttt{B005} Lean formalization
depends solely on Mathlib and imports no external analytic number
theory or GRH vendor modules. Kernel checking certifies the formalized
proof terms relative to the stated Lean definitions and does not
replace independent mathematical peer review.
\par\endgroup

\clearpage
\section*{Project and acknowledgments}
This work is part of LAMPAS, a project led by the author on Goldbach's
problem and the parity problem in sieve theory. The author thanks the
maintainers and contributors of ProofMesh for developing the platform
and its LAMPAS workbench.
ProofMesh was used to coordinate distributed AI agents that proposed
and reviewed proofs. The unified complex-polynomial construction for
every fixed gap fraction \(0<\eta<1\) and the degree obstruction at
\(\eta=1\) grew out of a platform submission documented in the
accompanying provenance archive, followed by independent platform
verification of the power-sum interpolation and contraction bounds.
Earlier precursor explorations on shorter gaps (via inverse-factorial
interpolation and a two-contour construction) provided helpful context.
OpenAI Codex assisted with organizing the source material and drafting
and revising the manuscript. The companion Lean~4.36.0 formalization depends solely on Mathlib, with zero external GRH or analytic vendor imports.
\par\medskip
\noindent\begin{minipage}{\linewidth}
\footnotesize
\begin{tabular}{@{}l@{\quad}l@{}}
ProofMesh & \url{https://github.com/ProofMesh-org/ProofMesh}\\
LAMPAS workbench & \url{https://github.com/ProofMesh-org/ProofMesh-Bench-LAMPAS}\\
LAMPAS knowledge base & \url{https://github.com/ProofMesh-org/ProofMesh-KB-LAMPAS}
\end{tabular}
\end{minipage}\par

\par\bigskip
\noindent\begin{minipage}{\linewidth}
\pdfbookmark[1]{Author information}{authorinfo}
{\centering\normalfont\scshape Author information\par}
\medskip
\footnotesize
{\centering\itshape Independent Researcher\par}
\par\medskip
\renewcommand{\arraystretch}{1.20}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\textit{Author} & \textit{Email} & \textit{ORCID iD}\\
Yu Peng &
\href{mailto:pyu137722@gmail.com}{\nolinkurl{pyu137722@gmail.com}} &
\href{https://orcid.org/0009-0007-3726-1983}{\nolinkurl{https://orcid.org/0009-0007-3726-1983}}\\
\end{tabular*}
\par\medskip
Correspondence to Yu Peng.
\end{minipage}

\end{document}